\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Non-degenerate sums of fractions and a symmetric equation with reciprocals},pdfauthor={Nour Eddine Nouar}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\fB}{\mathfrak{B}}
\newcommand{\bq}{\mathbf{q}}
\newcommand{\sm}{\smallsetminus}

\title[Sums of fractions and an equation with reciprocals]{Non-degenerate sums of fractions and a symmetric equation with reciprocals}
\author{Nour Eddine Nouar}
\address{Independent researcher}
\email{im.nouar.noureddine@gmail.com}
\date{December 2026}

\begin{document}

\begin{abstract}
For a fixed integer $r\ge2$ we show that the equation $1/x_1+\dots+1/x_r=1/y_1+\dots+1/y_r$ has $O_{r,\epsilon}(N^{r-1+\epsilon})$ solutions in positive integers $x_i,y_i\le N$ for which $(y_1,\dots,y_r)$ is not a permutation of $(x_1,\dots,x_r)$. This bound is recorded as a conjecture of Konyagin and Korolev in the problem sessions of the conference \emph{Combinatorial and Additive Number Theory} of 2016, where the exponent $r-1/4$ is quoted as known; it is best possible up to the factor $N^\epsilon$. Previously, for $r\ge3$ the exponent $r-r/(2(2r-1))$ followed from an asymptotic formula of Konyagin and Korolev for the number of all solutions, and for $r=2$ a sharper bound follows from a theorem of Heath-Brown. As a consequence of our bound, the number $J_r(N)$ of solutions in which no $x_i$ is equal to a $y_j$ is $O_{r,\epsilon}(N^{r-1+\epsilon})$, and $J_3(N)=N^{2+o(1)}$. The main tool is a bound for sums of fractions with arbitrary denominators: for even $k\ge6$ and $1\le n\le Q$, the equation $\sum_{i\le k}a_i/q_i=0$ has $O_{k,\epsilon}(n^{k/2+1}Q^{k/2-1+\epsilon})$ solutions in reduced fractions with $0<|a_i|\le n$ and $q_i\le Q$ in which no non-empty proper subsum vanishes.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The equation}
Let $r\ge2$ and $N\ge1$ be integers, and consider the equation
\begin{equation}\label{eq:main}
\frac1{x_1}+\dots+\frac1{x_r}=\frac1{y_1}+\dots+\frac1{y_r},\qquad1\le x_i,y_i\le N,
\end{equation}
in integers $x_i$, $y_i$. A solution $(x,y)$ is \emph{trivial} if $(y_1,\dots,y_r)$ is a permutation of $(x_1,\dots,x_r)$, and \emph{irreducible} if no $x_i$ is equal to a $y_j$. Let $I_r(N)$, $F_r(N)$ and $J_r(N)$ be the numbers of all solutions, of the non-trivial solutions and of the irreducible solutions. An irreducible solution is non-trivial, so $J_r(N)\le F_r(N)$; and $F_2(N)=J_2(N)$, since for $r=2$ an equality $x_i=y_j$ forces the remaining two variables to be equal.

Konyagin and Korolev \cite{KK16,KK17} proved that $J_r(N)\le N^{r-r/(2(2r-1))+o(1)}$ for fixed $r\ge3$ \cite[Theorem~1]{KK17}, and that $J_r(N)\ge c_rN^{\lfloor2r/3\rfloor}$ for large $N$, with $c_r>0$; they write that perhaps $J_r(N)=N^{\lfloor2r/3\rfloor+o(1)}$ \cite[Section~5]{KK17}. For $r=2$, the theorem of Heath-Brown on Cayley's cubic surface \cite{HB} gives $I_2(N)=2N^2+O(N(\log N)^7)$ for $N\ge2$, as noted in \cite[Section~1]{KK16}, so that $F_2(N)=J_2(N)\ll N(\log N)^7$ in the same range. In the problem sessions of the conference \emph{Combinatorial and Additive Number Theory} \cite[2016, Problem Session~IV]{Mi}, Konyagin poses the problem for the non-trivial solutions: the notes record the bound $F_r(N)=O_r(N^{r-1/4})$ of Konyagin and Korolev, and their conjecture that the upper bound should be $O_r(N^{r-1+o(1)})$. For fixed $r\ge3$ the asymptotic formula of \cite[Theorem~2]{KK17} for $I_r(N)$ gives slightly more than the first of these, namely $F_r(N)\le N^{r-r/(2(2r-1))+o(1)}$, since the trivial solutions number $r!\,N^r+O_r(N^{r-1})$.

\begin{theorem}\label{thm:equation}
For every integer $r\ge2$ and every $\epsilon>0$,
\[
\Big\lfloor\frac N6\Big\rfloor N^{r-2}\le F_r(N)\ll_{r,\epsilon}N^{r-1+\epsilon}\qquad(N\ge1).
\]
\end{theorem}

So the conjectured bound holds, and the exponent $r-1$ cannot be lowered; the lower bound comes from an example recorded in the same notes \cite{Mi}. For $r=2$ the upper bound is weaker than the one quoted above, and the proof gives $F_2(N)\ll N(\log2N)^7$ (see the proof of Lemma~\ref{lem:counts}); for $r\ge3$ it is new.

\begin{corollary}\label{cor:equation}
Let $r\ge2$ be an integer and $\epsilon>0$. Then, for $N\ge1$,
\begin{enumerate}[label=\textup{(\roman*)}]
\item $J_r(N)\ll_{r,\epsilon}N^{r-1+\epsilon}$;
\item $\lfloor N/2\rfloor\big(\lfloor N/2\rfloor-1\big)\le J_3(N)\ll_\epsilon N^{2+\epsilon}$, so that $J_3(N)=N^{2+o(1)}$;
\item $I_r(N)=r!\,N^r+O_{r,\epsilon}(N^{r-1+\epsilon})$.
\end{enumerate}
\end{corollary}

Part (i) lowers the exponent $r-r/(2(2r-1))$ of \cite[Theorem~1]{KK17} to $r-1$ for every fixed $r\ge3$. Part (ii) is the case $r=3$ of the equality that Konyagin and Korolev consider possible; the lower bound is their construction. For $r\ge4$ we have $r-1>\lfloor2r/3\rfloor$, and the order of $J_r(N)$ remains unknown (Remark~\ref{rem:Jr}). Part (iii) replaces the remainder $N^{r-r/(2(2r-1))+o(1)}$ of \cite[Theorem~2]{KK17} by $N^{r-1+\epsilon}$. For $r=2$, parts (i) and (iii) are contained in the results quoted above, which have a power of $\log N$ in place of $N^\epsilon$. The estimates of \cite{KK16,KK17} are explicit in $r$ and remain non-trivial when $r$ grows slowly with $N$: the formula of \cite[Theorem~2]{KK17} is asymptotic for $3\le r\le\frac18(\log N)^{1/3}$ \cite[Remark~1]{KK17}. Ours are for fixed $r$, and we have not tracked the dependence on $r$.

\subsection{Sums of fractions}
Write $[k]=\{1,\dots,k\}$. A solution of $\sum_{i=1}^ka_i/q_i=0$ is \emph{non-degenerate} if $\sum_{i\in I}a_i/q_i\ne0$ for every non-empty proper subset $I$ of $[k]$, as in \cite[Section~4.1]{BK}.

\begin{theorem}\label{thm:fractions}
Let $k\ge6$ be even, let $n_i\ge1$ and $Q_i\ge1$ be real numbers, $1\le i\le k$, and put
\[
\rho^*=\max\Big(1,\max_i\frac{Q_i}{n_i}\Big),\qquad Y^*=\max(2,Q_1,\dots,Q_k,n_1,\dots,n_k).
\]
For every $\epsilon>0$ the number of non-degenerate solutions $(a,\bq)\in\Z^k\times\N^k$ of
\[
\sum_{i=1}^{k}\frac{a_i}{q_i}=0,\qquad q_i\le Q_i,\quad(a_i,q_i)=1,\quad0<|a_i|\le n_i,
\]
is $\ll_{k,\epsilon}(Y^*)^{\epsilon}(\rho^*)^{k/2-1}\prod_in_i$. In particular, for $n_i=n$ and $Q_i=Q$ with $1\le n\le Q$, it is $\ll_{k,\epsilon}n^{k/2+1}Q^{k/2-1+\epsilon}$.
\end{theorem}

For even $k$, the number of all solutions of $\sum_ia_i/q_i\in\Z$ with $(a_i,q_i)=1$, $|a_i|\le n\le Q$ and $q_i\le Q$ is $\ll_k(\log Q)^{O_k(1)}(nQ)^{k/2}$, which is best possible up to the power of $\log Q$ because of the diagonal solutions \cite[Section~1.3]{BK}; Theorem~\ref{thm:fractions} saves the factor $Q/n$, up to $Q^\epsilon$, for the non-degenerate solutions of $\sum_ia_i/q_i=0$. For $k=4$ the bound $(n^3Q)^{1+\epsilon}$, of the same shape, is \cite[Theorem~1.4]{FM}; its proof rests on \cite{HB}, and the proof of Theorem~\ref{thm:fractions} does not work for $k=4$ (Remark~\ref{rem:k4}). For odd $k\ge3$, Bloom and Kuperberg \cite[Theorem~3]{BK} bound the number of all solutions by $(\log Q)^{O_k(1)}n^{(k+1)/2}Q^{(k-1)/2}$. They also give a heuristic, which they attribute to Browning, according to which the non-degenerate solutions should number $n^{k-1}Q$ up to powers of $\log Q$, and they state the corresponding bound as a conjecture for odd $k$ \cite[Conjecture~1]{BK}; the bound of Theorem~\ref{thm:fractions} is larger than this by the factor $(Q/n)^{k/2-2}$.

Theorem~\ref{thm:equation} follows from Theorem~\ref{thm:fractions} with $n_i=1$ and $Q_i=N$, from \cite[Theorem~3]{BK} and from \cite{HB}: a solution of \eqref{eq:main} splits into minimal vanishing subsums, a minimal subsum of two terms is an equality $x_i=y_j$, and the three results bound the number of minimal subsums with an even number $j\ge6$ of terms, with an odd number of terms, and with four terms (Section~\ref{sec:equation}).

For the count of Theorem~\ref{thm:fractions} with $n_i=n$, $Q_i=Q$ and $1\le n\le Q$, a recent preprint of Keraitis \cite{Ke} claims, for even $k\ge6$, the bound $n^k(Q/n)^{k/2-\sigma_k+o(1)}$ up to a power of $\log Q$, with explicit numbers $\sigma_k$ such that $\sigma_k>1$ for $6\le k\le14$ and $\sigma_k<1$ for $k\ge16$. It starts from the same factorisation of the denominators and from the statement of Lemma~\ref{lem:crossden}; its counting arguments are different from ours, and we have not verified them. If correct, its exponent of $Q/n$ is smaller than the exponent $k/2-1$ of Theorem~\ref{thm:fractions} for $6\le k\le14$ and larger for $k\ge16$, and in the deduction just described it would give the upper bound of Theorem~\ref{thm:equation} for $3\le r\le7$. The preprint also claims, for odd $k\ge5$, bounds for the non-degenerate solutions with a smaller exponent of $Q/n$ than in \cite[Theorem~3]{BK}; if correct, with the second inequality of Lemma~\ref{lem:blocks} its claims would give $J_r(N)\le N^{r-\sigma_{2r}+o(1)}$ for $4\le r\le7$, which is smaller than the bound of Corollary~\ref{cor:equation}\,(i).

\subsection{The method}
The proof of Theorem~\ref{thm:fractions} has three steps.

\emph{Factorisation.} To the denominators $q_1,\dots,q_k$ we attach integers $g_S$, indexed by the subsets $S$ of $[k]$: the prime $p$ occurs in $g_S$ as many times as there are exponents $\ell\ge1$ for which $p^\ell$ divides exactly the $q_i$ with $i\in S$. Then $q_i=\prod_{S\ni i}g_S$, and two factors $g_S$, $g_T$ are coprime unless one of the sets $S$, $T$ contains the other. These are Dedekind's relative greatest common divisors, used for sums of fractions in \cite[Appendix~A]{BK}. For a solution, $g_S=1$ when $S$ has one element, and the solutions are sorted by the dyadic sizes $G_S$ of the $g_S$.

\emph{Two halves.} Split $[k]$ into two sets $X$ and $Z$ of $r=k/2$ elements. The sum $t$ of the fractions with index in $X$ is minus the sum over $Z$, so its denominator involves only the $g_S$ with $S$ meeting both sets. This gives one divisibility condition for each set $S\subseteq X$; we use the conditions along a decreasing sequence $X=X_r\supset X_{r-1}\supset\dots\supset X_2$ to choose the $g_{X_m}$ as divisors of known integers, and the other conditions to place a product of unknown factors in a residue class (Lemma~\ref{lem:sideA}). The fractions with index in $Z$ then have a known sum, and they are counted one by one as primitive points of lattices in the plane (Lemma~\ref{lem:sideB}).

\emph{The choice of the halves.} The resulting bound depends on $X$, on the sequence of the $X_m$ and on the sizes $G_S$. That some choice gives the exponent $k/2-1$ for every system of sizes is a statement about non-negative real numbers attached to the subsets of $[k]$ (Proposition~\ref{prop:choice}). We prove it by averaging over the admissible sets $X$; that there are any, and that the average is small enough, are statements about hypergraphs in which no two edges meet in exactly one point: the first follows from a criterion of Lov\'asz, of which we include a short recolouring proof, and the second from a charging argument (Proposition~\ref{prop:Cr}).

\subsection{Notation}
Throughout, $\N=\{1,2,\dots\}$, $(a,b)$ denotes the greatest common divisor of the integers $a$ and $b$ in conditions such as $(a_i,q_i)=1$, $p$ denotes a prime, $v_p$ the $p$-adic valuation on the rational numbers, and $\tau$ the divisor function; the denominator of a rational number is its denominator in lowest terms. For a statement $P$, $[P]$ is $1$ if $P$ holds and $0$ otherwise. The notations $f\ll g$ and $f=O(g)$ mean that $|f|\le Cg$ with a constant $C$ that may depend only on the parameters shown as subscripts, except in Section~\ref{sec:halves}, where the convention is stated. The symbol $\cS_k$ denotes the family of the subsets of $[k]$ with at least two elements, and an \emph{$r$-set} is a subset of $[k]$ with $r$ elements. We use the divisor bound
\begin{equation}\label{eq:divisor}
\tau(z)\ll_\epsilon z^\epsilon\qquad(z\ge1);
\end{equation}
in particular the number of ordered factorisations of $z$ into $s$ factors is at most $\tau(z)^s\ll_{s,\epsilon}z^\epsilon$.

\section{Level factors}\label{sec:factors}

\subsection{The factors}
Let $k\ge2$ and $\bq=(q_1,\dots,q_k)\in\N^k$. For a prime $p$ and an integer $\ell\ge1$ put $I_\ell(p)=\{i\in[k]:p^\ell\mid q_i\}$, and for a non-empty $S\subseteq[k]$ put
\[
e_p(S)=\#\{\ell\ge1:I_\ell(p)=S\},\qquad g_S=g_S(\bq)=\prod_pp^{e_p(S)}.
\]
If the $q_i$ are squarefree, $g_S$ is the product of the primes that divide $q_i$ exactly for $i\in S$. A \emph{rational solution} is a pair $(a,\bq)\in\Z^k\times\N^k$ with $(a_i,q_i)=1$ for all $i$ and $\sum_{i=1}^ka_i/q_i=0$; non-degenerate rational solutions are defined as in Section~\ref{sec:intro}, and they have $a_i\ne0$ for all $i$.

\begin{lemma}\label{lem:factors}
\begin{enumerate}[label=\textup{(\roman*)}]
\item $q_i=\prod_{S\ni i}g_S$ for every $i$.
\item For every prime $p$ the sets $S$ with $p\mid g_S$ form a chain under inclusion. Hence $(g_S,g_T)=1$ whenever neither of $S$, $T$ contains the other.
\item If $(a,\bq)$ is a rational solution, then $g_S=1$ for every $S$ with one element.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) $v_p(q_i)=\#\{\ell\ge1:i\in I_\ell(p)\}=\sum_{S\ni i}e_p(S)$. (ii) $I_1(p)\supseteq I_2(p)\supseteq\cdots$. (iii) Let $p$ divide some $q_i$ and $L=\max_iv_p(q_i)\ge1$. If $I_L(p)=\{i\}$, then $p\nmid a_i$, so $a_i/q_i$ has valuation $-L$ while the other terms have valuation greater than $-L$, and the sum is not $0$. Hence $|I_L(p)|\ge2$; as every non-empty $I_\ell(p)$ contains $I_L(p)$, no $I_\ell(p)$ has exactly one element.
\end{proof}

Part (iii) is the observation used in an argument of Karatsuba; see \cite[Lemma~4]{KK17}. For a prime $p$ we write $\cC_p$ for the chain of the sets $S$ with $p\mid g_S$, so that $e_p(S)=v_p(g_S)$ and $v_p(q_i)=\sum_{S\in\cC_p,\,S\ni i}e_p(S)$, and for a set $J$ we put
\begin{equation}\label{eq:Ap}
A_p(J)=\sum_{S\in\cC_p,\ S\supsetneq J}e_p(S).
\end{equation}
In Section~\ref{sec:halves} the same notation is used for families of integers $g_S$, indexed by a subfamily of $\cS_k$, that are coprime whenever their index sets are not nested: $\cC_p$ is then the set of the index sets $S$ with $p\mid g_S$, which is a chain.

\begin{lemma}\label{lem:crossden}
Let $(a,\bq)$ be a rational solution and $A$ a non-empty proper subset of $[k]$. The denominator of $\sum_{i\in A}a_i/q_i$ divides the product of the $g_S$ over the sets $S$ that meet both $A$ and its complement.
\end{lemma}

\begin{proof}
Fix $p$ and write $\cC_p$ as $S_1\supsetneq S_2\supsetneq\dots\supsetneq S_u$. If $S_j$ meets $A$, so does $S_{j'}$ for $j'<j$; so the sets of $\cC_p$ that meet $A$ are $S_1,\dots,S_x$ for some $x\ge0$, and $v_p(q_i)\le\sum_{j\le x}e_p(S_j)$ for $i\in A$. In the same way the sets of $\cC_p$ that meet the complement of $A$ are $S_1,\dots,S_y$, and $v_p(q_i)\le\sum_{j\le y}e_p(S_j)$ for $i\notin A$. As $\sum_{i\in A}a_i/q_i=-\sum_{i\notin A}a_i/q_i$, its valuation is at least $-\sum_{j\le\min(x,y)}e_p(S_j)$; and $S_j$ meets both $A$ and its complement exactly when $j\le\min(x,y)$.
\end{proof}

\subsection{Primitive points of a lattice}

\begin{lemma}\label{lem:lattice}
Let $H\subseteq\Z^2$ be a subgroup of finite index $d$, and let $U,V>0$. The number of points $(x,y)\in H$ with $|x|\le U$, $|y|\le V$ and $x$, $y$ coprime is at most $2+8UV/d$.
\end{lemma}

\begin{proof}
Let $\mathcal E$ be the set of the points of $H$ in $[-U,U]\times[-V,V]$. If $\mathcal E$ lies on a line, this line passes through the origin and contains at most two points with coprime coordinates. Otherwise the convex hull $\mathcal D$ of $\mathcal E$ is a polygon with vertices in $H$ and non-empty interior, and $\mathcal E=H\cap\mathcal D$. By Pick's theorem for the lattice $H$, the area of $\mathcal D$ is $d(I+B/2-1)$, where $I$ and $B$ are the numbers of points of $H$ in the interior and on the boundary of $\mathcal D$. As $I+B/2-1\ge(|\mathcal E|-2)/2$ and the area is at most $4UV$, we get $|\mathcal E|\le2+8UV/d$.
\end{proof}

\section{The two halves}\label{sec:halves}

In this section and the next, $k=2r$ with $r\ge3$.

\subsection{Boxes}
A \emph{box} $\fB$ is given by powers of two $G_S\ge1$, $S\in\cS_k$, and real numbers $n_i\ge1$, $i\in[k]$. Let $N(\fB)$ be the number of non-degenerate rational solutions $(a,\bq)$ with $G_S\le g_S(\bq)<2G_S$ for all $S\in\cS_k$ and $|a_i|\le n_i$ for all $i$, and put
\[
\Gamma_i=\prod_{S\ni i}G_S,\qquad\varrho_i=\frac{\Gamma_i}{n_i},\qquad Y=\max(2,\Gamma_1,\dots,\Gamma_k,n_1,\dots,n_k),
\]
the product being over the $S\in\cS_k$ that contain $i$. By Lemma~\ref{lem:factors} the solutions counted have $\Gamma_i\le q_i<2^{2^k}\Gamma_i$. All the integers that occur below are at most $Y^{O_k(1)}$ in absolute value; by \eqref{eq:divisor}, a given non-zero integer of this size has $\ll_{k,\epsilon}Y^\epsilon$ divisors, and $\ll_{k,\epsilon}Y^\epsilon$ factorisations into at most $2^k$ factors. The constants implied by $\ll$ depend on $k$ and $\epsilon$ only.

Fix a partition $[k]=X\sqcup Z$ with $|X|=|Z|=r$. A set $S\in\cS_k$ is \emph{cross} if it meets $X$ and $Z$, and \emph{internal} to $X$ (to $Z$) if it is contained in $X$ (in $Z$). Put $D_X=\prod_{S\ \mathrm{cross}}G_S$.

\subsection{The half counted through divisibility conditions}
A \emph{peeling} of $X$ is a sequence $(i_r,i_{r-1},\dots,i_3)$ of distinct elements of $X$, with no further condition; put $X_r=X$ and $X_{m-1}=X_m\sm\{i_m\}$ for $3\le m\le r$, so that $|X_m|=m$ for $2\le m\le r$. For $3\le m\le r$ let
\[
\cP_m=\{J:\ i_m\in J\subsetneq X_m,\ |J|\ge2\},\qquad\cT_m=\{T\in\cS_k:\ T\cap X_m=\{i_m\}\},
\]
\[
\Pi_m=\prod_{J\in\cP_m}G_J,\qquad C_m=\prod_{T\in\cT_m}G_T .
\]
A set of $\cT_m$ is cross or internal to $X$.

\begin{lemma}\label{lem:sideA}
Let $\fB$ be a box, $[k]=X\sqcup Z$ a partition into $r$-sets and $(i_r,\dots,i_3)$ a peeling of $X$. Consider the families formed by
\begin{itemize}
\item integers $g_S\in[G_S,2G_S)$, for the sets $S\in\cS_k$ that are cross or internal to $X$, such that $(g_S,g_T)=1$ whenever neither of $S$, $T$ contains the other, and
\item integers $a_b$ with $0<|a_b|\le n_b$, for $b\in X$, such that $(a_b,q_b)=1$, where $q_b=\prod_{S\ni b}g_S$, the product being over the $S\in\cS_k$ that contain $b$,
\end{itemize}
such that the denominator of $t=\sum_{b\in X}a_b/q_b$ divides $\prod_{S\ \mathrm{cross}}g_S$, and such that $\sum_{b\in A}a_b/q_b\ne0$ for every non-empty $A\subseteq X$. The number of these families is
\[
\ll_{k,\epsilon}Y^\epsilon D_X\prod_{b\in X}n_b\prod_{m=3}^{r}\max\Big(1,\frac{\Pi_m}{C_m}\Big).
\]
\end{lemma}

\begin{proof}
For a family as in the lemma and a prime $p$, let $e_p(S)=v_p(g_S)$, let $\cC_p$ be the chain of the sets $S$ with $p\mid g_S$, and define $A_p$ by \eqref{eq:Ap}; then $v_p(q_b)=\sum_{S\in\cC_p,\,S\ni b}e_p(S)$ for $b\in X$. For $J\subseteq X$ write $\sigma_J=\sum_{b\in J}a_b/q_b$.

\emph{The basic inequality.} If $J\subseteq X$, $|J|\ge2$ and $p\mid g_J$, then
\begin{equation}\label{eq:basic}
v_p(\sigma_J)\ge-A_p(J).
\end{equation}
Indeed $\sigma_J=t-\sum_{b\in X\sm J}a_b/q_b$. A set $S\in\cC_p$ that is cross, or that contains some $b\in X\sm J$, is not contained in $J$; as $\cC_p$ is a chain that contains $J$, such a set contains $J$ strictly. Hence $v_p(q_b)\le A_p(J)$ for $b\in X\sm J$, and $v_p(t)\ge-\sum_{S\ \mathrm{cross}}e_p(S)\ge-A_p(J)$ by the condition on the denominator of $t$.

\emph{The divisibility conditions.} Let $J\subseteq X$ with $|J|\ge2$. For $b\in J$ put $q_b^J=\prod_{T\ni b,\,T\not\supseteq J}g_T$, so that $q_b=q_b^J\prod_{T\supseteq J}g_T$, and
\begin{equation}\label{eq:MJ}
M_J=\sum_{b\in J}a_b\prod_{b'\in J\sm\{b\}}q_{b'}^J,\qquad\text{so that}\qquad\sigma_J=\frac{M_J}{\prod_{T\supseteq J}g_T\cdot\prod_{b\in J}q_b^J}.
\end{equation}
Then $M_J\ne0$, since $\sigma_J\ne0$, and
\begin{equation}\label{eq:div}
g_J\mid M_J .
\end{equation}
Indeed, if $p\mid g_J$, then $v_p\big(\prod_{T\supseteq J}g_T\big)=e_p(J)+A_p(J)$, and \eqref{eq:basic} and \eqref{eq:MJ} give $v_p(M_J)\ge e_p(J)$. The integer $M_J$ is a polynomial in the $a_b$ with $b\in J$ and in the $g_T$ for which $T\cap J$ is a non-empty proper subset of $J$.

\emph{The variables.} Every $J\subseteq X$ with $|J|\ge2$ is either one of the sets $X_m$, $2\le m\le r$, which we call the \emph{stages}, or belongs to exactly one family $\cP_m$, namely for the least $m$ with $J\subseteq X_m$. A set belongs to at most one family $\cT_m$: if $T\cap X_m=\{i_m\}$ and $T\cap X_{m'}=\{i_{m'}\}$ with $m<m'$, then $T\cap X_m\subseteq(T\cap X_{m'})\sm\{i_{m'}\}=\emptyset$. No stage belongs to a family $\cT_m$, since $X_{m'}\cap X_m=X_{\min(m,m')}$ has at least two elements. Put
\[
h_m=\prod_{T\in\cT_m}g_T\qquad(3\le m\le r),
\]
the \emph{variable of step $m$}; thus $C_m\le h_m<2^{2^k}C_m$ and $h_m\mid q_{i_m}$. A set $J\in\cP_{m'}$ may belong to $\cT_m$ for some $m$; then $m<m'$, since for $m\ge m'$ we have $J\cap X_m=J\ne\{i_m\}$. We call such $J$ \emph{moved}, and the other sets of the families $\cP_m$ \emph{free}.

\emph{The order of the choices.} We choose
\begin{enumerate}[label=(\alph*)]
\item the $a_b$, $b\in X$, and the $g_S$ for the free sets and for the cross sets that belong to no $\cT_m$;
\item then, for $m=2,3,\dots,r$ in turn: first, if $m\ge3$, the integer $h_m$ and its factorisation into the $g_T$, $T\in\cT_m$ (the \emph{residue step}); then $g_{X_m}$ (the \emph{divisor step}).
\end{enumerate}
This fixes every $g_S$ of the family. We shall use the following remark: \emph{if $2\le m\le r$ and $T\in\cS_k$ meets $X_m$ in a non-empty set different from $X_m$, then $g_T$ is fixed in \textup{(a)}, or in the residue step $m''$ for some $m''\le m$, or in the divisor step $m''$ for some $m''<m$; and if moreover $m\ge3$ and $T\cap X_m\ne\{i_m\}$, then $m''<m$ in all cases.} Indeed, if $T=X_{m''}$, then $T\cap X_m=X_{\min(m,m'')}\ne X_m$ gives $m''<m$; if $T\in\cT_{m''}$ with $m''>m$, then $X_m\subseteq X_{m''}\sm\{i_{m''}\}$ and $T\cap X_m=\emptyset$; and $T\in\cT_m$ means $T\cap X_m=\{i_m\}$.

\emph{The divisor step.} Let $2\le m\le r$. By the remark, the $g_T$ for which $T\cap X_m$ is a non-empty proper subset of $X_m$ are known at this step; so the integer $M_{X_m}\ne0$ is known, and by \eqref{eq:div} $g_{X_m}$ is one of its $\ll Y^\epsilon$ divisors.

\emph{The residue step.} Let $3\le m\le r$. For $J\in\cP_m$ the set $J\cap X_m=J$ is different from $X_m$ and from $\{i_m\}$; by the remark, $g_J$ is known before this step. Let $p$ be a prime that divides $\prod_{J\in\cP_m}g_J$, put $E_p=\sum_{J\in\cP_m}e_p(J)\ge1$, and let $J_p$ be the largest set of $\cC_p\cap\cP_m$.
\begin{enumerate}[label=(\arabic*)]
\item \emph{$p$ does not divide $h_m$.} Let $T\in\cT_m$. If $T\subseteq J_p$, then $T=T\cap X_m=\{i_m\}$; if $J_p\subseteq T$, then $J_p\subseteq T\cap X_m=\{i_m\}$. Both are impossible, as $|T|\ge2$ and $|J_p|\ge2$; so $g_T$ is prime to $g_{J_p}$, hence to $p$.
\item \emph{$v_p(q_{i_m})=A_p(J_p)+E_p$.} A set $S\in\cC_p$ that contains $i_m$ either contains $J_p$ strictly, or is contained in $J_p$, and then it belongs to $\cP_m$. Conversely the sets $S\in\cC_p$ with $S\supsetneq J_p$ contain $i_m$, and the sets of $\cC_p\cap\cP_m$ contain $i_m$ and are contained in $J_p$.
\item \emph{The congruence.} By \eqref{eq:basic} and (2), $v_p(q_{i_m}\sigma_{J_p})\ge E_p$. Now
\[
q_{i_m}\sigma_{J_p}=a_{i_m}+h_mw_p,\qquad w_p=\sum_{b\in J_p\sm\{i_m\}}a_b\,\frac{q_{i_m}/h_m}{q_b},
\]
and for $b\in J_p\sm\{i_m\}$
\[
\frac{q_{i_m}/h_m}{q_b}=\prod_{\substack{T\ni i_m,\ T\not\ni b\\T\notin\cT_m}}g_T\Big/\prod_{T\ni b,\ T\not\ni i_m}g_T,
\]
since the sets that contain both $i_m$ and $b$ are not in $\cT_m$ and cancel. Every set $T$ in this quotient meets $X_m$ in a non-empty set different from $X_m$ and from $\{i_m\}$, so $g_T$ is known by the remark. Thus the rational number $w_p$ is known. As $p\mid q_{i_m}$, the integer $a_{i_m}$ is prime to $p$; so $v_p(h_mw_p)=0$, hence $v_p(w_p)=0$ by (1), and
\[
h_m\equiv-a_{i_m}w_p^{-1}\pmod{p^{E_p}}
\]
in the ring of the rational numbers with denominator prime to $p$. Thus, given the earlier choices, either $v_p(w_p)\ne0$ and no family of the lemma continues them, or $h_m$ lies in a known residue class modulo $p^{E_p}$.
\end{enumerate}
By the Chinese remainder theorem, $h_m$ lies in one residue class modulo $\prod_pp^{E_p}=\prod_{J\in\cP_m}g_J\ge\Pi_m$. As $C_m\le h_m<2^{2^k}C_m$, there are at most $1+2^{2^k}C_m/\Pi_m$ values of $h_m$, and each is a product of its factors $g_T$ in $\ll Y^\epsilon$ ways.

\emph{The count.} Let $F$ be the product of the $G_J$ over the free sets, $C_m^\circ$ the product of the $G_T$ over the moved sets $T\in\cT_m$, and $C_m^\times=C_m/C_m^\circ$, the product over the cross sets of $\cT_m$. Each moved set belongs to exactly one $\cP_{m'}$ and to exactly one $\cT_m$, so $F\prod_mC_m^\circ=\prod_m\Pi_m$; and the cross sets that belong to no $\cT_m$ have product $D_X/\prod_mC_m^\times$. As $g_S\in[G_S,2G_S)$ takes $G_S$ values, the number of families is
\[
\ll Y^{\epsilon}\prod_{b\in X}n_b\cdot\frac{D_X}{\prod_mC_m^\times}\cdot F\cdot\prod_{m=3}^r\Big(1+\frac{C_m}{\Pi_m}\Big)=Y^{\epsilon}D_X\prod_{b\in X}n_b\prod_{m=3}^r\Big(\frac{\Pi_m}{C_m}+1\Big),
\]
since $F/\prod_mC_m^\times=\prod_m\Pi_m/(C_m^\circ C_m^\times)=\prod_m\Pi_m/C_m$. As $\Pi_m/C_m+1\le2\max(1,\Pi_m/C_m)$, the lemma follows.
\end{proof}

\subsection{The half with a given sum}
Order $Z$ as $j_1,\dots,j_r$ and put $Z_s=\{j_s,\dots,j_r\}$. For $1\le s\le r-1$ let
\[
\cT'_s=\{T\in\cS_k:\ T\cap Z_s=\{j_s\}\},\qquad K_s=\prod_{\substack{S\subseteq Z_s,\ j_s\in S\\|S|\ge2}}G_S,\qquad C'_s=\prod_{T\in\cT'_s}G_T .
\]

\begin{lemma}\label{lem:sideB}
Let $\fB$ be a box and $j_1,\dots,j_r$ an order of $Z$. Let integers $g_S\in[G_S,2G_S)$ be given for the cross sets $S$, and let $s_0$ be a rational number. Consider the families formed by integers $g_S\in[G_S,2G_S)$ for the sets $S\in\cS_k$ internal to $Z$, such that $(g_S,g_T)=1$ whenever $S$ and $T$ are cross or internal to $Z$ and neither contains the other, and by integers $a_b$ with $0<|a_b|\le n_b$, for $b\in Z$, such that $(a_b,q_b)=1$, where $q_b=\prod_{S\ni b}g_S$ with $S$ running over $\cS_k$, and $\sum_{b\in Z}a_b/q_b=s_0$. The number of these families is
\[
\ll_{k,\epsilon}Y^\epsilon\prod_{s=1}^{r-1}\Big(1+\frac{n_{j_s}K_s}{C'_s}\Big),
\]
uniformly in $s_0$ and in the given $g_S$.
\end{lemma}

\begin{proof}
Let $e_p(S)=v_p(g_S)$, and let $\cC_p$ be the chain of the sets $S$, cross or internal to $Z$, with $p\mid g_S$. For $s=1,\dots,r-1$ in turn we choose the pair $(a_{j_s},f_s)$, where $f_s=\prod_{S\subseteq Z_s,\,S\ni j_s}g_S$, and then the factorisation of $f_s$ into its $g_S$. Before step $s$ the following are known: the $g_S$ that are cross or contain one of $j_1,\dots,j_{s-1}$; the number $\sigma_s=\sum_{b\in Z_s}a_b/q_b=s_0-\sum_{s'<s}a_{j_{s'}}/q_{j_{s'}}$; and $c=q_{j_s}/f_s$, the product of the $g_S$ with $S\ni j_s$ that are not contained in $Z_s$. Every $T\in\cT'_s$ is cross or contains an earlier $j_{s'}$, so $D=\prod_{T\in\cT'_s}g_T\ge C'_s$ is known. Let $p$ divide $D$, put $\delta_p=v_p(D)$ and $\lambda=v_p(q_{j_s})$, and let $T_0$ be the smallest set of $\cC_p\cap\cT'_s$.

A set $S\in\cC_p$ that contains $j_s$ contains $T_0$: otherwise $S\subsetneq T_0$, so $S\cap Z_s=\{j_s\}$ and $S\in\cT'_s$, against the choice of $T_0$. As $T_0$ is not contained in $Z_s$, no such $S$ is contained in $Z_s$; hence $p\nmid f_s$ and $v_p(c)=\lambda$.

Let $b\in Z_s$, $b\ne j_s$, and let $S\in\cC_p$ contain $b$. Then $S$ is contained in no $T\in\cT'_s$, so it contains every set of $\cC_p\cap\cT'_s$ strictly; thus $j_s\in S$ and $S\notin\cT'_s$. Hence $v_p(q_b)\le\lambda-\delta_p$.

So $\sigma_s-a_{j_s}/q_{j_s}$ has valuation at least $-(\lambda-\delta_p)$, and multiplying by $q_{j_s}=cf_s$ we get $v_p(uf_s-a_{j_s})\ge\delta_p$ with $u=\sigma_sc$. As $a_{j_s}$ and $f_s$ are prime to $p$, the known number $u$ has valuation $0$ (otherwise there is nothing to count), and $a_{j_s}\equiv uf_s\pmod{p^{\delta_p}}$.

By the Chinese remainder theorem these congruences put $(a_{j_s},f_s)$ in a subgroup of $\Z^2$ of index $D\ge C'_s$. The point is primitive, since $f_s\mid q_{j_s}$ and $(a_{j_s},q_{j_s})=1$; and $|a_{j_s}|\le n_{j_s}$, $0<f_s<2^{2^k}K_s$. By Lemma~\ref{lem:lattice} there are at most $2+2^{2^k+3}n_{j_s}K_s/C'_s$ such points, and $f_s$ splits into its $g_S$ in $\ll Y^\epsilon$ ways. After step $r-1$ every $g_S$ internal to $Z$ is fixed, as such $S$ contains some $j_s$ with $s\le r-1$; so $q_{j_r}$ is fixed, and $a_{j_r}=q_{j_r}\sigma_r$ is determined.
\end{proof}

\subsection{The bound for a box and a choice of halves}

\begin{proposition}\label{prop:block}
Let $\fB$ be a box. For every partition $[k]=X\sqcup Z$ into $r$-sets, every peeling of $X$ and every order of $Z$,
\[
N(\fB)\ll_{k,\epsilon}Y^\epsilon\,\Xi\prod_{b=1}^kn_b,\qquad\Xi=\prod_{m=3}^r\max\Big(1,\frac{\Pi_m}{C_m}\Big)\cdot\frac{D_X}{\prod_{b\in Z}n_b}\cdot\prod_{s=1}^{r-1}\Big(1+\frac{n_{j_s}K_s}{C'_s}\Big).
\]
\end{proposition}

\begin{proof}
Let $(a,\bq)$ be counted by $N(\fB)$ and $g_S=g_S(\bq)$. By Lemma~\ref{lem:factors}, $q_b=\prod_{S\ni b}g_S$ with $S$ running over $\cS_k$, the $g_S$ are coprime whenever their sets are not nested, and $(a,\bq)$ is determined by the family $\mathcal F_X$ formed by the $g_S$ with $S$ cross or internal to $X$ and the $a_b$ with $b\in X$, together with the family $\mathcal F_Z$ formed by the $g_S$ with $S$ internal to $Z$ and the $a_b$ with $b\in Z$. The family $\mathcal F_X$ satisfies the hypotheses of Lemma~\ref{lem:sideA}: the denominator of $t$ divides the product of the cross $g_S$ by Lemma~\ref{lem:crossden} with $A=X$, and the sums over the non-empty $A\subseteq X$ do not vanish by non-degeneracy. Given $\mathcal F_X$, the family $\mathcal F_Z$ is counted by Lemma~\ref{lem:sideB} with $s_0=-t$.
\end{proof}

Multiplying out, $\Xi=\prod_m\max(1,\Pi_m/C_m)\cdot\sum_{L\subseteq[r-1]}\Theta_L$ with
\[
\Theta_L=\frac{D_X}{\prod_{b\in Z}n_b}\prod_{s\in L}\frac{n_{j_s}K_s}{C'_s}.
\]
For $S\in\cS_k$ and an $r$-set $T$ put $\omega_T(S)=|S\cap T|-1+[S\subseteq T]$ if $S\cap T\ne\emptyset$, and $\omega_T(S)=0$ otherwise.

\begin{lemma}\label{lem:terms}
For every partition, every order of $Z$ and every $L\subseteq[r-1]$,
\[
\Theta_L=\prod_{b\in Z\sm j(L)}\varrho_b\cdot\prod_{S\in\cS_k}G_S^{e_L(S)},\qquad j(L)=\{j_s:s\in L\},
\]
with integers $e_L(S)\le0$; and $e_\emptyset(S)=-\omega_Z(S)$. In particular $\Theta_L\le R^{\,r-|L|}$ if $R\ge1$ and $\varrho_b\le R$ for all $b$.
\end{lemma}

\begin{proof}
Write $n_b=\Gamma_b/\varrho_b$. Let $S\in\cS_k$ and $A=S\cap Z$. If $A=\emptyset$, $G_S$ does not occur. Otherwise let $\mathrm{first}(A)$ and $\mathrm{last}(A)$ be the first and the last element of $A$ in the order of $Z$. The factor $K_s$ contains $G_S$ if and only if $S\subseteq Z$ and $j_s=\mathrm{first}(A)$, and $C'_s$ contains $G_S$ if and only if $j_s=\mathrm{last}(A)$. Hence
\[
e_L(S)=[S\ \text{cross}]-|A\sm j(L)|+[S\subseteq Z,\ \mathrm{first}(A)\in j(L)]-[\mathrm{last}(A)\in j(L)].
\]
The first and the third term add up to at most $1$, and $|A\sm j(L)|+[\mathrm{last}(A)\in j(L)]\ge1$, since $\mathrm{last}(A)$ lies in $j(L)$ or in $A\sm j(L)$; so $e_L(S)\le0$. For $L=\emptyset$ the formula gives $1-|A|$ for cross $S$ and $-|A|$ for $S\subseteq Z$, that is $-\omega_Z(S)$. The last assertion follows from $G_S\ge1$.
\end{proof}

So, if $R\ge1$ and $\varrho_b\le R$ for all $b$, then $\Xi\le2^{r-1}R^{\,r-1}$ as soon as $\Pi_m\le C_m$ for $3\le m\le r$ and $\Theta_\emptyset\le R^{\,r-1}$. In the next section we show that some choice of $X$ and of its peeling achieves this.

\section{The choice of the halves}\label{sec:choice}

\subsection{The statement}
Let $\gamma_S\ge0$ ($S\in\cS_k$), $\Lambda\ge0$ and $\beta_b$ ($b\in[k]$) be real numbers with
\begin{equation}\label{eq:hyp}
\beta_b\le\Lambda\qquad\text{and}\qquad\beta_b\le\kappa_b:=\sum_{S\ni b}\gamma_S\qquad(b\in[k]).
\end{equation}
For an $r$-set $T$ put $\Delta_T=\sum_{b\in T}\beta_b-\sum_{S\in\cS_k}\omega_T(S)\gamma_S$. For $A\subseteq[k]$ with $|A|\ge2$ and $a\in A$ put
\[
\ell(A,a)=\sum_{\substack{J\subsetneq A,\ a\in J\\|J|\ge2}}\gamma_J-\sum_{\substack{S\in\cS_k\\S\cap A=\{a\}}}\gamma_S .
\]
A set $A$ is \emph{peelable} if $|A|=2$, or if $|A|\ge3$ and some $a\in A$ has $\ell(A,a)\le0$ and $A\sm\{a\}$ is peelable.

With $\gamma_S=\log_2G_S$, $\beta_b=\log_2\varrho_b$ and $\Lambda=\log_2R$, we have $\log_2\Theta_\emptyset=\Delta_Z$ by Lemma~\ref{lem:terms} and $\log_2(\Pi_m/C_m)=\ell(X_m,i_m)$; and $X$ is peelable if and only if some peeling of $X$ has $\Pi_m\le C_m$ for $3\le m\le r$.

\begin{proposition}\label{prop:choice}
Let $r\ge3$ and $k=2r$. Under \eqref{eq:hyp} there is a peelable $r$-set $X$ with $\Delta_{[k]\sm X}\le(r-1)\Lambda$.
\end{proposition}

\subsection{Two inequalities}

\begin{lemma}\label{lem:exchange}
If $A\cap B=\{a\}$ with $|A|,|B|\ge2$, then $\ell(A,a)+\ell(B,a)\le0$.
\end{lemma}

\begin{proof}
Every $J\subsetneq A$ with $a\in J$ and $|J|\ge2$ satisfies $J\cap B=\{a\}$, so it occurs in the negative part of $\ell(B,a)$; and the same holds with $A$ and $B$ exchanged. As $\gamma\ge0$, the claim follows.
\end{proof}

\begin{lemma}\label{lem:one}
If $T$ is an $r$-set, $A\subseteq T$, $|A|\ge2$ and $a\in A$, then $\Delta_T+\ell(A,a)\le(r-1)\Lambda$.
\end{lemma}

\begin{proof}
Using $\beta_b\le\Lambda$ for $b\in T\sm\{a\}$ and $\beta_a\le\kappa_a$, we get $\Delta_T+\ell(A,a)\le(r-1)\Lambda-\sum_S\gamma_S\,c(S)$ with
\[
c(S)=\omega_T(S)-[a\in S]-[S\subsetneq A,\ a\in S]+[S\cap A=\{a\}].
\]
If $S\subseteq T$, then $\omega_T(S)=|S|$ and $c(S)\ge|S|-2\ge0$. If $S$ meets $T$ and its complement and $a\notin S$, then $c(S)=|S\cap T|-1\ge0$. If $S$ meets $T$ and its complement and $a\in S$, then $S\not\subseteq A$ and $c(S)=|S\cap T|-2+[S\cap A=\{a\}]\ge0$, since $|S\cap T|=1$ forces $S\cap A=\{a\}$. If $S\cap T=\emptyset$, then $c(S)=0$.
\end{proof}

\subsection{Cores}
A \emph{core} is a set $W\subseteq[k]$ with $3\le|W|\le r$ and $\ell(W,b)>0$ for every $b\in W$. By Lemma~\ref{lem:exchange}, no two cores meet in exactly one point. A set $A$ with $2\le|A|\le r$ that contains no core is peelable: by induction on $|A|$, if $|A|\ge3$ then $A$ is not a core, so some $a\in A$ has $\ell(A,a)\le0$, and $A\sm\{a\}$ contains no core.

\begin{lemma}\label{lem:reduction}
Proposition~\ref{prop:choice} follows from the following statement.

$(C_r)$\quad Let $k=2r$, and let $\cK$ be a family of subsets of $[2r]$ with sizes between $3$ and $r$, no two of which meet in exactly one point, such that an $r$-set contains a member of $\cK$ if and only if its complement does. Let $\cL$ be the family of the $r$-sets that contain no member of $\cK$. Then $\cL\ne\emptyset$, and $\Omega(S):=\sum_{T\in\cL}\omega_T(S)\ge|S|\,|\cL|/(2r)$ for every $S\in\cS_{2r}$.
\end{lemma}

\begin{proof}
Suppose that Proposition~\ref{prop:choice} fails, and call an $r$-set $T$ \emph{large} if $\Delta_T>(r-1)\Lambda$. By Lemma~\ref{lem:one} every $\ell(A,a)$ with $A\subseteq T$, $|A|\ge2$ and $a\in A$ is negative when $T$ is large, so a large set contains no core. Let $\cK$ be the family of the cores and $\cL$ the family of the core-free $r$-sets. If $T\in\cL$, then $T$ is peelable, as shown before the lemma, so $T^c=[k]\sm T$ is large, as the proposition fails; hence $T^c$ is core-free, so peelable, and $T$ is large. Thus $\cL$ is closed under complements and all its members are large; so the family of the $r$-sets that contain a core is closed under complements too, and $\cK$ satisfies the hypotheses of $(C_r)$. Every point lies in exactly $|\cL|/2$ members of $\cL$. With $\mu=|\cL|/(2r)\le|\cL|/2$, \eqref{eq:hyp} and $\sum_b\kappa_b=\sum_S|S|\gamma_S$ give
\[
\sum_{T\in\cL}\Delta_T=\frac{|\cL|}2\sum_b\beta_b-\sum_S\Omega(S)\gamma_S\le\Big(\frac{|\cL|}2-\mu\Big)2r\Lambda+\sum_S\big(\mu|S|-\Omega(S)\big)\gamma_S\le|\cL|(r-1)\Lambda,
\]
by the inequality for $\Omega(S)$ in $(C_r)$. Since $\cL\ne\emptyset$ by $(C_r)$ and all its members are large, the left side exceeds $|\cL|(r-1)\Lambda$: a contradiction.
\end{proof}

\subsection{Proof of the combinatorial statement}

\begin{proposition}\label{prop:Cr}
$(C_r)$ holds for every $r\ge3$.
\end{proposition}

\begin{proof}
\emph{$\cL\ne\emptyset$.} The hypergraph $\cK$ on $[2r]$ is $2$-colourable; this is a criterion of Lov\'asz \cite{Lov}, and we include a short proof. Take a colouring of $[2r]$ in two colours with the fewest monochromatic members of $\cK$, and suppose that $E\in\cK$ is monochromatic. Recolour one point $v\in E$. Then $E$ is no longer monochromatic. If a member $F\ni v$ became monochromatic, all points of $F\sm\{v\}$ have the new colour of $v$, which is not the colour of $E$; as $|F\cap E|\ne1$, $F$ contains a point $w\ne v$ of $E$, which kept the colour of $E$: a contradiction. So the number of monochromatic members decreases, which contradicts the choice. In a $2$-colouring without monochromatic members, the larger colour class has at least $r$ points, and any $r$ of them form a member of $\cL$, since a member of $\cK$ inside a colour class would be monochromatic.

\emph{Sets $S$ with $|S|\ge3$.} By hypothesis $\cL$ is closed under complements. For a pair $T,T^c$ of complementary members of $\cL$ and $x=|S\cap T|$, $\omega_T(S)+\omega_{T^c}(S)=|S|-2+2[x\in\{0,|S|\}]\ge|S|-2\ge|S|/r$, as $|S|\ge3\ge2r/(r-1)$. Summing over the $|\cL|/2$ pairs gives $\Omega(S)\ge|S||\cL|/(2r)$.

\emph{Pairs $S=\{a,b\}$.} Here $\omega_T(S)=2[S\subseteq T]$, and the claim says that among the partitions $\{T,T^c\}$ of $[2r]$ into two members of $\cL$, which we call \emph{good}, at least a fraction $1/r$ put $a$ and $b$ on the same side. Call a good partition \emph{separating} or \emph{joining} accordingly. Here and below we write $A\sm\{t\}\cup\{b\}$ for $(A\sm\{t\})\cup\{b\}$. For a separating partition $(T_a,T_b)$ with $a\in T_a$, $b\in T_b$, its \emph{$b$-swaps} are the partitions $(T_a\sm\{t\}\cup\{b\},\,T_b\sm\{b\}\cup\{t\})$, $t\in T_a\sm\{a\}$, and its \emph{$a$-swaps} are $(T_a\sm\{a\}\cup\{u\},\,T_b\sm\{u\}\cup\{a\})$, $u\in T_b\sm\{b\}$; they put $a$ and $b$ on the same side, and they may be good or not.

(i) \emph{Let $\Phi_b$ be the set of the $t\in T_a\sm\{a\}$ whose $b$-swap is good. Every member of $\cK$ contained in the side $T_a\sm\{t\}\cup\{b\}$ of a $b$-swap that is not good lies in $\{a,b\}\cup \Phi_b$.} Indeed, let $t$ give a $b$-swap that is not good. As the family of the $r$-sets containing a member of $\cK$ is closed under complements, both sides of the swap contain a member of $\cK$; let $W\subseteq T_a\sm\{t\}\cup\{b\}$ be one. Then $b\in W$, as $T_a$ contains none. Let $t'\ne t$ be another point of $T_a\sm\{a\}$ whose $b$-swap is not good, and $W'\subseteq T_b\sm\{b\}\cup\{t'\}$ a member of $\cK$; then $t'\in W'$, as $T_b$ contains none. The two sets $T_a\sm\{t\}\cup\{b\}$ and $T_b\sm\{b\}\cup\{t'\}$ meet in $\{t'\}$, so $W\cap W'\subseteq\{t'\}$, and $t'\notin W$, since otherwise $|W\cap W'|=1$. This proves (i). In particular $\Phi_b\ne\emptyset$, since a member of $\cK$ has at least three points (if no $b$-swap fails to be good, $\Phi_b=T_a\sm\{a\}$); and if $\Phi_b=\{u\}$, then $\{a,b,u\}\in\cK$, because some $b$-swap is not good, as $|T_a\sm\{a\}|=r-1\ge2$. The same holds for $a$-swaps, with a set $\Phi_a\subseteq T_b\sm\{b\}$.

(ii) \emph{Charging.} A separating partition sends the charge $1/(2|\Phi_b|)$ along each of its good $b$-swaps and the charge $1/(2|\Phi_a|)$ along each of its good $a$-swaps; in total it sends $1$. Let $\{V,V^c\}$ be a joining partition with $a,b\in V$. For $u\in V^c$ it is the $b$-swap, with $t=u$, of the partition $(V\sm\{b\}\cup\{u\},\,V^c\sm\{u\}\cup\{b\})$, and the $a$-swap, with the same $u$, of the partition $(V^c\sm\{u\}\cup\{a\},\,V\sm\{a\}\cup\{u\})$; and it is a swap of no other partitions, since a partition is recovered from one of its swaps and from the point exchanged with $b$, or with $a$, which lies on the side of the swap that does not contain $a$ and $b$. As these swaps are good, $u$ lies in the set $\Phi_b$, respectively $\Phi_a$, of the sending partition, so each charge it receives is $1/(2|\Phi_b|)$ or $1/(2|\Phi_a|)$. By (i) and its analogue for $a$-swaps (which uses $|T_b\sm\{b\}|=r-1\ge2$), each charge is therefore at most $1/4$, unless the corresponding set $\Phi_b$ or $\Phi_a$ is $\{u\}$, in which case it is $1/2$ and $\{a,b,u\}\in\cK$.

(iii) \emph{At most $r-2$ points $u\in V^c$ have $\{a,b,u\}\in\cK$.} Suppose that $r-1$ of them do, take one of them, $u_1$, a set $V_0\subseteq V\sm\{a,b\}$ with $|V_0|=r-3$, and let $d$ be the remaining point of $V\sm\{a,b\}$. The $r$-set $\{a,b,u_1\}\cup V_0$ contains a member of $\cK$, so its complement $\{d\}\cup(V^c\sm\{u_1\})$ contains a member $W'$. For every other $u$ with $\{a,b,u\}\in\cK$ we have $\{a,b,u\}\cap W'\subseteq\{u\}$, so $u\notin W'$. Then $W'$ lies in $\{d\}$ together with at most one point of $V^c$, so $|W'|\le2$: a contradiction.

Let $\Psi$ be the set of the $u\in V^c$ with $\{a,b,u\}\in\cK$; by (iii), $|\Psi|\le r-2$. Each of the $r$ points $u\in V^c$ brings at most two charges to $\{V,V^c\}$, one along a $b$-swap and one along an $a$-swap; by (ii) each of them is at most $1/2$, and at most $1/4$ if $u\notin\Psi$. So the joining partition $\{V,V^c\}$ receives at most $|\Psi|\cdot1+(r-|\Psi|)\cdot\frac12=\frac r2+\frac{|\Psi|}2\le r-1$. As every separating partition sends $1$ and only joining partitions receive, the number of separating good partitions is at most $r-1$ times the number of joining ones, which is the claim.
\end{proof}

Lemma~\ref{lem:reduction} and Proposition~\ref{prop:Cr} prove Proposition~\ref{prop:choice}.

\begin{remark}\label{rem:k4}
For $r=2$ the inequality for $|S|=3$ in the proof of $(C_r)$ fails, as $\omega_T(S)+\omega_{T^c}(S)=1<3/2$, and Proposition~\ref{prop:choice} itself fails for $k=4$: with $\gamma_S=2\Lambda/5$ for the four sets of size $3$, $\gamma_S=0$ for the other sets and $\beta_b=\Lambda>0$ (so that $\kappa_b=6\Lambda/5$), every $2$-set $T$ has $\Delta_T=2\Lambda-4\Lambda/5=6\Lambda/5>\Lambda$.
\end{remark}

\subsection{The bound for a box}

\begin{proposition}\label{prop:blockh}
Let $R\ge1$ be real and $\fB$ a box with $\varrho_b\le R$ for all $b$. Then $N(\fB)\ll_{k,\epsilon}Y^\epsilon R^{\,k/2-1}\prod_bn_b$.
\end{proposition}

\begin{proof}
Apply Proposition~\ref{prop:choice} with $\gamma_S=\log_2G_S\ge0$, $\beta_b=\log_2\varrho_b$ and $\Lambda=\log_2R\ge0$; then $\kappa_b=\log_2\Gamma_b$ and $\beta_b=\kappa_b-\log_2n_b\le\kappa_b$. It gives a peelable $X$, hence a peeling of $X$ with $\Pi_m\le C_m$ for $3\le m\le r$, and $\Theta_\emptyset=2^{\Delta_Z}\le R^{\,r-1}$ for $Z=[k]\sm X$. By Lemma~\ref{lem:terms}, $\Theta_L\le R^{\,r-1}$ also for $L\ne\emptyset$. So $\Xi\le2^{r-1}R^{\,r-1}$ for any order of $Z$, and Proposition~\ref{prop:block} gives the claim.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:fractions}}
Let $k=2r\ge6$. The solutions counted are non-degenerate rational solutions. Sort them by the powers of two $G_S$ with $G_S\le g_S(\bq)<2G_S$, $S\in\cS_k$; as $g_S\le q_i\le Y^*$ for $i\in S$, there are at most $(1+\log_2Y^*)^{2^k}$ possibilities. The solutions with given $G_S$ are among those counted by $N(\fB)$ for the box $\fB$ formed by these $G_S$ and by the $n_i$ of the theorem. If one of them exists, then $\Gamma_i\le q_i\le Q_i$, so that $\varrho_i\le Q_i/n_i\le\rho^*$ for all $i$, and the number $Y$ of the box is at most $Y^*$. By Proposition~\ref{prop:blockh} with $R=\rho^*$, the number of solutions is $\ll_{k,\epsilon}(1+\log_2Y^*)^{2^k}(Y^*)^\epsilon(\rho^*)^{r-1}\prod_in_i$, and $(1+\log_2Y^*)^{2^k}\ll_{k,\epsilon}(Y^*)^\epsilon$ as $Y^*\ge2$; replacing $\epsilon$ by $\epsilon/2$ gives the bound of the theorem. For $n_i=n$ and $Q_i=Q$ with $1\le n\le Q$ we have $\rho^*=Q/n$, $Y^*\le2Q$ and $(\rho^*)^{r-1}n^{2r}=n^{r+1}Q^{r-1}$. \qed

\section{The equation with reciprocals}\label{sec:equation}

For integers $j\ge2$ and $N\ge1$ let $\nu_j(N)$ be the number of pairs $(\eta,\bq)\in\{-1,1\}^j\times\N^j$ with $q_i\le N$ for all $i$ that are non-degenerate solutions of $\sum_{i\le j}\eta_i/q_i=0$.

\begin{lemma}\label{lem:blocks}
For integers $r\ge2$ and $N\ge1$,
\[
F_r(N)\le\sum_{\pi}\prod_{B\in\pi}\nu_{|B|}(N),
\]
where $\pi$ runs over the partitions of $[2r]$ into sets with at least two elements, not all of which have exactly two elements. The same inequality holds for $J_r(N)$ with $\pi$ restricted to the partitions into sets with at least three elements.
\end{lemma}

\begin{proof}
Let $(x,y)$ be a solution of \eqref{eq:main}, and put $t_i=1/x_i$ and $t_{r+i}=-1/y_i$ for $1\le i\le r$, so that $\sum_{i\le2r}t_i=0$. Among the partitions of $[2r]$ into non-empty sets $B$ with $\sum_{i\in B}t_i=0$, take one, $\pi$, with the largest number of sets. Then no set $B\in\pi$ has a non-empty proper subset with vanishing sum, since otherwise $B$ could be split in two. As $t_i\ne0$, every $B\in\pi$ has at least two elements; and if $B=\{i,i'\}$, then $t_i=-t_{i'}$, so that $B=\{i,r+j\}$ with $x_i=y_j$. If all the sets of $\pi$ have two elements, they define a bijection $i\mapsto j$ with $x_i=y_j$, and the solution is trivial; if one of them has two elements, the solution is not irreducible. Finally, for a given $\pi$, the solution is determined by the tuples $(t_i)_{i\in B}$, $B\in\pi$, and the number of possibilities for the tuple indexed by $B$, with the elements of $B$ taken in increasing order, is at most $\nu_{|B|}(N)$.
\end{proof}

\begin{lemma}\label{lem:counts}
Put $\theta_2=1$, $\theta_j=(j-1)/2$ for odd $j\ge3$ and $\theta_j=j/2-1$ for even $j\ge4$. For every integer $j\ge2$ and every $\epsilon>0$ we have $\nu_j(N)\ll_{j,\epsilon}N^{\theta_j+\epsilon}$ for $N\ge1$.
\end{lemma}

\begin{proof}
For $N=1$ we have $\nu_j(1)\le2^j$, so we may assume $N\ge2$; this is the range in which \cite[Theorem~3]{BK} is stated. For $j=2$ the two denominators are equal and the signs opposite, so $\nu_2(N)=2N$. For odd $j$, every pair counted is a solution of $\sum_ia_i/q_i\in\Z$ with $(a_i,q_i)=1$, $|a_i|\le1$ and $q_i\le N$, and there are $\ll_j(\log N)^{O_j(1)}N^{(j-1)/2}$ of these by \cite[Theorem~3]{BK} with $n=1$ and $Q=N$. For even $j\ge6$ the bound is Theorem~\ref{thm:fractions} with $n_i=1$ and $Q_i=N$, for which $\rho^*=Y^*=N$.

Let $j=4$. The map $(\eta,\bq)\mapsto(\eta_1q_1,\dots,\eta_4q_4)$ is a bijection from the pairs counted by $\nu_4(N)$ onto the set of the $\xi\in\Z^4$ with $0<|\xi_i|\le N$, $\sum_i1/\xi_i=0$ and $\xi_i+\xi_{i'}\ne0$ for $i\ne i'$: a non-empty proper subsum that vanishes has two terms, since no term is $0$ and a vanishing subsum of three terms would force the fourth term to vanish. These $\xi$ are the integer points with $\max_i|\xi_i|\le N$ on Cayley's cubic surface $\sum_i\prod_{i'\ne i}X_{i'}=0$ that lie on none of its nine lines $X_i=X_{i'}=0$ and $X_{i_1}+X_{i_2}=X_{i_3}+X_{i_4}=0$. Heath-Brown \cite{HB} proved that the number of such points with coprime coordinates and $\max_i|\xi_i|\le B$ is $\ll B(\log B)^6$; as this number is bounded for bounded $B$, it is $\ll B(\log2B)^6$ for all $B\ge1$. Summing over the greatest common divisor $h\le N$ of the coordinates, with $B=N/h$, gives $\nu_4(N)\ll N(\log2N)^7$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:equation}]
\emph{The upper bound.} Let $\pi$ be a partition as in Lemma~\ref{lem:blocks}, with $u$ sets of two elements, $o$ sets of odd size and $e$ sets of even size at least $4$. As the sizes add up to $2r$,
\[
\sum_{B\in\pi}\theta_{|B|}=u+\sum_{|B|\ \mathrm{odd}}\frac{|B|-1}2+\sum_{\substack{|B|\ \mathrm{even}\\|B|\ge4}}\Big(\frac{|B|}2-1\Big)=r-\frac o2-e .
\]
The number $o$ is even, and $o\ge2$ or $e\ge1$ because not all sets of $\pi$ have two elements; so the sum is at most $r-1$. The number of partitions of $[2r]$ depends on $r$ only, and a partition $\pi$ has at most $r$ sets; so Lemma~\ref{lem:blocks} and Lemma~\ref{lem:counts}, applied with $\epsilon/r$ in place of $\epsilon$, give $F_r(N)\ll_{r,\epsilon}N^{r-1+\epsilon}$.

\emph{The lower bound.} For $1\le z\le N/6$ and $1\le w_3,\dots,w_r\le N$,
\[
x=(2z,6z,w_3,\dots,w_r),\qquad y=(3z,3z,w_3,\dots,w_r)
\]
is a solution of \eqref{eq:main}, as $1/(2z)+1/(6z)=2/(3z)$. It is not trivial: the integer $3z$ occurs two more times in $y$ than in $x$. There are $\lfloor N/6\rfloor N^{r-2}$ such solutions. This is the example recorded after the conjecture in \cite[2016, Problem Session~IV]{Mi}, where $1/(4z)$ is printed in place of $1/(6z)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:equation}]
(i) $J_r(N)\le F_r(N)$. (ii) The upper bound is (i). For the lower bound, which is the case $r=3$ of the construction in \cite[Section~5]{KK17}, let $1\le c,d\le N/2$ with $c\ne d$; then $x=(2c,2c,d)$, $y=(c,2d,2d)$ is a solution of \eqref{eq:main}, both sides being $1/c+1/d$, and it is irreducible, since none of $2c=c$, $2c=2d$, $d=c$, $d=2d$ holds. (iii) The trivial solutions are the pairs $(x,y)$ in which $y$ is a permutation of $x$. A given $x$ has at most $r!$ permutations, and exactly $r!$ if its coordinates are distinct; so their number lies between $r!\,N(N-1)\cdots(N-r+1)$ and $r!\,N^r$, and it is $r!\,N^r+O_r(N^{r-1})$. Add Theorem~\ref{thm:equation}.
\end{proof}

\begin{remark}\label{rem:Jr}
In the proof of Theorem~\ref{thm:equation}, the partitions with exponent $r-1$ are those with $o/2+e=1$. For the irreducible solutions these are the partition with the single set $[2r]$ and the partitions into two sets of odd size, and the exponent $r-1$ reflects the bounds $N^{r-1+\epsilon}$ and $N^{(j-1)/2+\epsilon}$ for the corresponding numbers $\nu_{2r}(N)$ and $\nu_j(N)$. If $\nu_j(N)\le N^{1+o(1)}$ held for every $j\ge3$, the second inequality of Lemma~\ref{lem:blocks} would give $J_r(N)\le N^{\lfloor2r/3\rfloor+o(1)}$, since a partition of $[2r]$ into sets with at least three elements has at most $\lfloor2r/3\rfloor$ sets; with the lower bound of \cite{KK17} this would be the equality $J_r(N)=N^{\lfloor2r/3\rfloor+o(1)}$. The bound $\nu_j(N)\le N^{1+o(1)}$ is known for $j=3$ \cite[Theorem~3]{BK}, a case that goes back to Blomer and Br\"udern, as noted in \cite[Section~1.3]{BK}, and for $j=4$ \cite{HB}; it is what the heuristic of \cite[Section~4.1]{BK} predicts, and for odd $j$ it is the case $n=1$ of \cite[Conjecture~1]{BK}.
\end{remark}

\section*{Use of AI tools}
This work was carried out with AI tools under the author's direction. The reading of the sources, the derivations, the exact computations, the Lean formalization and the drafting of this paper were done with Anthropic's Claude models (Claude Fable~5.2 and Claude Opus~5.5, in Claude Code). A model from another family (OpenAI Codex) was also used to check selected derivations. The statements described as formalized have been checked by the Lean kernel. The Lean formalization is publicly available at \url{https://github.com/nouar-nour-eddine/sums-of-fractions-lean4}. A Palomar-format package of the formalization has passed mechanical verification (Comparator, with both the Lean and nanoda kernels). Any remaining errors are the author's responsibility, and corrections are welcome.

\end{document}